\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=160mm,height=241mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={The Aldous-Fill stationary cover-time bound at small and large orders},
  pdfauthor={Wren Aquila}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\avg}{avg}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\op}{\mathrm{op}}
\newcommand{\F}{\mathrm F}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\res}{\mathcal R}
\newcommand{\cov}{\Sigma}
\newcommand{\dd}{\mathrm d}
\newcommand{\cb}{\mathcal C}
\newcommand{\score}{\mathcal Q}
\newcommand{\rankvec}{\xi}
\allowdisplaybreaks[1]
\title{The Aldous--Fill stationary cover-time bound\\ at small and large orders}
\author{Wren Aquila}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Aldous and Fill conjectured that a reversible chain on $n$ states
started in stationarity has expected cover time at least
$(n-1)H_{n-1}$. We prove this for $n\le36$ and for $\log n\ge2000$.
For $n\ge2$ in these ranges, only simple random walk on the complete
graph attains the bound. We minimize the cover-occupation energy over
weighted networks, using the starting law to charge for time spent
at each vertex.
Two independent discovery orders give a variance inequality at a
minimum. We express the excess over the complete graph in terms of
the order of first visits. For large orders, a change of rates bounds
the probability of avoiding a state while covering a prescribed set.
We use this to control the last few discoveries and prove the result
by descent. For small orders the first-visit identity gives one
quadratic form per order, for which we supply rational certificates.
\end{abstract}

\section{Introduction}

Write $C$ for the cover time of a discrete-time Markov chain on $n$
states. The initial state counts as visited at time zero. Put
$H_j=\sum_{a=1}^j 1/a$, with $H_0=0$. All logarithms are natural.
For simple random walk on $K_n$, the mean waiting time with $k$ states
still unseen is $(n-1)/k$. Aldous and Fill ask whether the resulting
mean cover time is minimal when the initial state has the stationary
law $\pi$ \cite[Open Problem 6.30]{AF}. The starting law matters.
For example, attach a leaf to $K_4$ and start there. The formulas for
the mean and the number of returns in \cite[Example 6.29]{AF} give
\[
       \E_{\rm leaf}C=1+3H_3+2(1+H_3)/4=95/12<25/3=4H_4 ,
\]
where the last value is the mean on $K_5$ \cite[p.~1]{Goel}.

\begin{theorem}\label{thm:main}
Let the chain be finite, irreducible and reversible. If $n\le36$ or
$\log n\ge2000$, then
\[
                     \E_\pi C\ \ge\ (n-1)H_{n-1}.
\]
For $n\ge2$ in these ranges, equality holds precisely when each
state moves uniformly to the other $n-1$ states. For $n=1$ both
sides are zero.
\end{theorem}

\paragraph{Network form.}
We prove a stronger statement. On a connected weighted network with
Laplacian $L$, run the continuous-time walk with generator $-L$ until
its cover time $C_{\rm ct}$. Start with a probability law $w$ and
charge $w_i$ per unit time spent at vertex $i$. The expected total
charge is the \emph{cover-occupation energy} of $w$. Write $\gamma(L)$
for its minimum over $w$. For $n\ge2$ in the ranges of
Theorem~\ref{thm:main} and $\tr L=n-1$, we prove
\[
       \gamma(L)=\min_w \E_w\int_0^{C_{\rm ct}}w_{X_s}\,\dd s
         \ \ge\ H_{n-1},
       \qquad \text{with equality exactly at } L=P:=I-\one\one\T/n .
\]
The large-order proof is independent of the finite certificates.
These results leave a finite middle range untreated.

\subsection*{Prior work}
Feige \cite{Feige} proved the asymptotically sharp lower bound
$(1-o(1))n\log n$ for unweighted graphs, even from the best initial
state. For stationary reversible chains with arbitrary weights,
Goel \cite[Theorem 1.1]{Goel} obtained the sharp leading term
$n\log n/(1-p_{\rm hold})$, where $p_{\rm hold}$ is the probability
of a holding step in stationarity.

Goel also proved the \emph{strict} Aldous--Fill inequality under
several explicit conditions for $n\ge e^{15}$. Put
$\delta=(3\log\log n+3.6)/\log n$. Write $v$ and $v_0$ for the
total variation distances from uniform of $\pi$ and of the stationary
law of the jump chain, respectively. By \cite[Theorem 1.1(2)--(3)]{Goel}
the inequality is strict whenever
\[
 p_{\rm hold}\ge\frac{2\log\log n+3.07}{\log n},\qquad
 v\ge\delta,\qquad\text{or}\qquad 1-(1-p_{\rm hold})(1-v_0)\ge\delta .
\]
Let $\mathsf P$ be the transition matrix and set
$\eta=1+\max(0,-\lambda_{\min}(\mathsf P))$. With $\lambda_1(\mathsf P)=1$,
write Kemeny's constant as $\sum_{j=2}^n(1-\lambda_j(\mathsf P))^{-1}$.
Goel \cite[Theorem 1.2]{Goel} proves strict inequality if this constant
is at least $3n(\log n)\sqrt\delta$, or at least $n(4\log\log n+1)$
when $\pi$ is uniform. The same theorem gives strict inequality if
$\tr(\mathsf P^{2j})/n\ge4\sqrt{\eta\delta}$ for some integer $j\ge1$,
or if the simple support has average degree at most $D$ for some
$D\ge2$ with $40\eta D\delta\le1$.
These criteria cover planar supports for $\log n\ge16500$,
supports of genus at most $g$ for $n\ge\max(12g,e^{20000})$,
and graphs excluding a fixed minor once $80D\delta\le1$ for the
corresponding average degree bound $D$ \cite[Corollary 1.3]{Goel}.
Goel \cite[Section~9]{Goel} lists the restrictions these bounds
impose simultaneously on any counterexample with $n\ge e^{15}$.

Goel's exact results also include weighted trees, cycles, unicyclic
graphs of order at least five and rank-one complete graphs, as well as
classes of dense unweighted regular graphs
\cite[Theorems 1.4--1.7]{Goel}.
Shmalo \cite[Theorem 1]{ShmaloSmall} proved the exact inequality with
uniqueness on three and four states. For simple random walk on
connected simple graphs, Shmalo \cite[Theorems 1.1--1.2]{ShmaloLarge}
proved it through order ten and at all sufficiently large orders,
allowing arbitrary holding probabilities.

We build on Goel's variational reduction, positive definiteness of the
cover-occupation matrix and Schur complement comparison
\cite[Lemma 2.1 and Theorem 1.4]{Goel}. Our discovery identity starts
from his first-visit telescoping formula \cite[Lemma 2.4(1)]{Goel}.
Long \cite[Theorem 1]{Long} disproved Goel's proposed degree-weighted
elimination inequality. Our descent uses a single vertex chosen at a
global minimum. Long also proved that the loopless uniformly weighted
complete graph is a strict local minimum of the stationary mean
up to common scaling at each fixed order $n\ge3$, even with holding
allowed.
This settles the local case of Goel's Open Problem~9.2 \cite{Goel}.
Theorem~\ref{thm:main} answers that problem for all positive edge
weights on $K_n$ when $5\le n\le36$.

\subsection*{Outline}
Under the optimal starting law the first and last discoveries have
the same distribution. Using two independent walks,
Section~\ref{sec:network} proves complete support at a minimum and
bounds the variance under this law by a multiple of the squared
Laplacian. Section~\ref{sec:order} writes the excess over the complete
graph as a positive term plus an error quadratic in $L^+-P$.

The challenge is to control this error even near the uniform network.
At large orders, Sections~\ref{sec:avoid} and~\ref{sec:large} isolate
a square and bound the remaining terms using the starting law and the
probability that two given vertices are among the last few discoveries.
Deleting one vertex at a time removes a temporary degree restriction.
At small orders, adding terms of conditional mean zero leads to a
positive definite form in $n(n-1)-1$ variables.
Sections~\ref{sec:finite}--\ref{sec:replay} give the construction and
its rational certificates.

\section{Minimizing the occupation energy}\label{sec:network}

For $n\ge2$ let $c_{ij}=c_{ji}\ge0$ be the conductances of a connected
network on $V$, with $c_{ii}=0$. Write
\[
 d_i=\sum_j c_{ij},\qquad L=\diag(d)-c,\qquad
 P=I-\one\one\T/n,\qquad A=L^+ .
\]
Thus $A$ inverts $L$ on the space $\one^\perp$ of contrasts and
vanishes on constants. A centered matrix has zero row and column sums.
We use column probabilities, coordinate vectors $e_i$ and the
Frobenius pairing $\ip{U}{V}=\tr(U\T V)$. Matrix inequalities refer
to the positive semidefinite order.

\subsection{The first and last laws}

Run the continuous-time walk with generator $-L$. For nonempty
$J\subseteq V$, let $Z_J$ be the inverse of $L$ restricted to rows and
columns outside $J$, padded with zeros, with $Z_V=0$. This is the
matrix of mean occupation times before first hitting $J$, by the
grounded Poisson equation. For starting law $w$ the hitting law is
\begin{equation}\label{eq:flux}
                 p_J=w-LZ_J w .
\end{equation}
Indeed the right side vanishes outside $J$, and on $J$ it counts the
initial mass and the expected incoming flux before stopping. For
nonempty $B\subseteq V$ set
\[
 \epsilon_J=(-1)^{|J|+1},\qquad
 G_B=\sum_{\varnothing\ne J\subseteq B}\epsilon_J Z_J,\qquad G=G_V .
\]
For $G$ this is Long's principal-inverse formula \cite[(2)]{Long},
with $J$ indexing the deleted vertices. Shmalo
\cite[Section~2, (2)]{ShmaloSmall} gives the corresponding alternating
sum for the stationary mean without holding.
At any time the alternating sum over nonempty subsets of the unseen
members of $B$ indicates that $B$ is still uncovered. Hence $G_Bw$
gives the expected occupations before covering $B$. All means are
finite, since from every state a covering walk has positive probability
in a bounded time. Similarly, summing the point masses at the first
member of $J$ in discovery order leaves just the last member of $B$.
Thus $I-LG_B$ sends the initial law to the law of the last discovery
in $B$.

For $B=V$ the cover-occupation energy of $w$ is $w\T G w$. We recall
Goel's variational argument \cite[Lemma 2.1(3)]{Goel}. A vertex can
be last exactly when deleting it leaves connected support.
Any such vertex can be last from every other start, and there are
at least two by taking leaves of a spanning tree. Thus the
column-stochastic matrix $Q=I-LG$ has a unique
stationary probability $\mu$, positive precisely on these vertices.
On contrasts $I-Q$ is self-adjoint for the inner product $x\T A y$,
with associated bilinear form $x\T G y$. Its eigenvalues are positive,
since $Q$ is an $\ell^1$ contraction and has no fixed contrast other
than zero. Also $LG\mu=0$, so $G\mu=\gamma\one$ with
$\gamma=\mu\T G\mu>0$ by the initial holding time. Splitting any
vector into a multiple of $\mu$ and a contrast gives
\begin{equation}\label{eq:min}
 G\succ0,\qquad \gamma=\gamma(L)=\min_{\one\T w=1} w\T G w,\qquad
 \mu=\frac{G^{-1}\one}{\one\T G^{-1}\one}.
\end{equation}
In particular $\gamma=1/(\one\T G^{-1}\one)$, as in
\cite[(2)]{Long}. The expected cost of covering $V$ when charging
$\mu_i$ per unit time at $i$ is $\gamma$ from \emph{every} start.

For the discrete chain take $c_{ij}$ proportional to the off-diagonal
stationary flows, symmetric by reversibility. With loop flows $\ell_i$
in the same units put $m_i=d_i+\ell_i$, so $\pi=m/(\one\T m)$.
Let $h$ be the vector of mean step counts to hit $J$. Multiplying
the first-step equation at $i\notin J$ by $m_i$ gives $(Lh)_i=m_i$.
Since $h$ vanishes on $J$, we have $h=Z_Jm$. Inclusion-exclusion
therefore gives $Gm$ as the vector of mean cover times.

Averaging and applying \eqref{eq:min} gives Goel's holding reduction
\cite[Lemma 2.2(2a)]{Goel}. See also Shmalo's holding identity
\cite[Proposition~3, (3)]{ShmaloSmall} and Long \cite[(3)]{Long}.
\begin{equation}\label{eq:discrete}
 \E_\pi C=\frac{m\T Gm}{\one\T m}
       \ge(\one\T m)\gamma\ge(\tr L)\gamma .
\end{equation}
If any loop flow is positive the last inequality is strict. Since
$\gamma(aL)=\gamma(L)/a$ for $a>0$, we normalize from now on by
\[
                \tr L=t=n-1,\qquad H=H_t .
\]
At $L=P$ symmetry gives uniform $\mu$ and $\gamma=H$ by the
complete-graph calculation. Thus \eqref{eq:discrete} reduces
Theorem~\ref{thm:main} to its network form.

\subsection{Two orders and the first variation}

For any initial law $w$ define
\[
 M_B(w)=\sum_{\varnothing\ne J\subseteq B}\epsilon_J p_Jp_J\T .
\]
It is supported on $B\times B$ and its row sums give the last law
on $B$. For two independent walks from $w$, restrict the two orders
of first appearances to $B$. For distinct $i,j\in B$, the sets $J$
whose first members are $i,j$ respectively must contain both, with
$i$ before $j$ in the first order and $j$ before $i$ in the second.
Optional members are exactly those later than $i$ in the first and
later than $j$ in the second. The alternating sum is $-1$ when the
orders have these orientations and there is no optional member, and
zero otherwise. In particular
\begin{equation}\label{eq:sign}
           (M_B(w))_{ij}\le0\quad(i\ne j),\qquad M_B(w)\succeq0 ,
\end{equation}
since this is a Laplacian plus a nonnegative diagonal.

\begin{proposition}\label{prop:minimum}
A global minimum at trace $t$ exists. At every such minimum the support
is complete, $\mu>0$, $\gamma\le H$ and
\begin{equation}\label{eq:circuit}
 \cb:=M_V(\mu)-\mu\mu\T=\frac{\gamma}{t}L^2,\qquad
 (L^2)_{ij}<0\quad(i\ne j),\qquad
 \cov:=\diag(\mu)-\mu\mu\T\preceq\frac{\gamma}{n}L^2 .
\end{equation}
\end{proposition}

\begin{proof}
The closed simplex of edge weights at fixed trace is compact. At a
disconnected limit some cut has weight $\epsilon\to0$. Choose the
side $S$ with $\mu(S)\ge1/2$. Paths starting there must exit before
finishing, so by Cauchy--Schwarz
\[
 \gamma\ge\mu_S\T L_{SS}^{-1}\mu_S
       \ge\frac{\mu(S)^2}{\one_S\T L_{SS}\one_S}
       \ge\frac1{4\epsilon}.
\]
Here vectors in a principal submatrix use just those coordinates.
Continuity on connected support follows from \eqref{eq:min}. The
uniform competitor gives $\gamma\le H$ at a minimum.

Put $h_J=Z_J\mu$ and $B_0=\sum_{J\ne\varnothing}\epsilon_J h_Jh_J\T$.
The grounded inverses and the formula for $\mu$ are smooth locally,
including along admissible variations of an incomplete support.
Differentiation, using $G\mu=\gamma\one$ and $\one\T\dot\mu=0$, gives
\[
 \dot\gamma=-\ip{B_0}{\dot L},\qquad
 \ip{L}{B_0}=\gamma,\qquad LB_0L=\cb .
\]
The second identity uses $Z_J L Z_J=Z_J$ and the third follows from
\eqref{eq:flux} and $\sum_J\epsilon_J p_J=\mu$.

Transferring weight from any present edge to any other pair shows
that $b_{ij}=(e_i-e_j)\T B_0(e_i-e_j)$ is maximal on every present
edge. Its maximum is $2\gamma/t$ by the weighted sum over edges.
Let $k=\gamma/t$ and let $\Omega$ have diagonal zero and off-diagonal
entries $k-b_{ij}/2$. Then $\Omega$ is entrywise nonnegative and supported
on missing edges. Expanding $b_{ij}$ and using $L\one=0$ gives
$\cb=kL^2+L\Omega L$. Pair with $\Omega$ to obtain
\[
 0\ge\ip{\cb}{\Omega}
    =k\ip{L^2}{\Omega}+\|L^{1/2}\Omega L^{1/2}\|_{\F}^2\ge0 .
\]
Indeed \eqref{eq:sign} gives the first sign, and on a missing edge
$(L^2)_{ij}=\sum_a c_{ia}c_{aj}\ge0$. The vanishing square says that
$\Omega$ vanishes as a form on contrasts. Testing $e_i-e_j$ gives
$\Omega_{ij}=0$.
Any incomplete connected support contains two nonadjacent vertices at
distance two. They would have $(L^2)_{ij}>0$, contradicting
$\cb=kL^2$. Thus all vertices can be last, and
$\cb_{ij}\le-\mu_i\mu_j<0$ for $i\ne j$.

To prove the variance bound, list the vertices with no vertex later
in both independent orders, in increasing order of the first walk.
Their positions in the other order strictly decrease. The list runs
from the second walk's last vertex to the first walk's last vertex.
Its consecutive pairs are exactly the oppositely ordered pairs with
no optional member in the count above. Indeed a common later vertex
can be extended to a maximal one between the pair, and domination of
either endpoint would itself supply an optional member. Conversely
any intervening maximal vertex is optional.

Close this path by one edge, using zero energy for a singleton list.
Then $\cb$ is half the expected Laplacian of the resulting circuit.
For the path edges this follows off the diagonal from the alternating
count and exchange of the two walks. Half the expected closing-edge
Laplacian is $\cov$ by independence of their last vertices. The row
sums determine the diagonals. On any real function the path energy
is at least $1/t$ times the closing energy, since the path has at most
$t$ edges. Hence $\cb\succeq(n/t)\cov$, as claimed.
\end{proof}

\subsection{Deleting one vertex}\label{sec:deletion}

For $n\ge3$ let $L_i$ be the Schur complement on removing $i$, and put
\[
 s_i=\frac{(L^2)_{ii}}{d_i}=d_i+\frac{\sum_{j\ne i}c_{ij}^2}{d_i},
 \qquad \gamma_n=\min_{\tr L=n-1}\gamma(L)
\]
where the minimum ranges over connected networks of order $n$.
The new conductances are $c_{jk}+c_{ji}c_{ik}/d_i$, and
$\tr L_i=t-s_i$. For each nonempty $J\subseteq V\setminus\{i\}$,
completing the square in the grounded system gives
\[
 \mu\T Z_J\mu=\mu_i^2/d_i+w\T Z_J(L_i)w,\qquad
 w_j=\mu_j+\mu_i c_{ij}/d_i\quad(j\ne i).
\]
The alternating sum over these $J$ is the cost to cover $V\setminus
\{i\}$. Since $w$ is a probability, we obtain the comparison of
\cite[proof of Theorem 1.4(2)]{Goel} and its rescaled form
\begin{equation}\label{eq:delete}
 \gamma(L)\ge\mu_i^2/d_i+\gamma(L_i),\qquad
 \gamma_{n-1}\le\frac{t-s_i}{t-1}\gamma(L).
\end{equation}
In particular at a minimum, if $\gamma_{n-1}=H_{t-1}$, then
\begin{equation}\label{eq:inductcap}
                s_i\le 1+\frac{t-1}{tH}\quad\text{for every }i .
\end{equation}
More generally, at any minimum with $s_i\le s$ for all $i$,
\begin{equation}\label{eq:degree}
 d_i\le (t/n)s_i\le D:=ts/n,\qquad \lambda_{\max}(L)^2\le2Ds .
\end{equation}
These follow from Cauchy--Schwarz on the incident weights and the
absolute row sums of $L^2$ in \eqref{eq:circuit}.

\section{An identity for the excess}\label{sec:order}

In this section the network is arbitrary with $\tr L=t$. Use the law
$\mu$ of \eqref{eq:min} for both starting and charging. Put
\[
 R=(I-\one\mu\T)A(I-\mu\one\T),\qquad g_i=R_{ii},\qquad E=A-P .
\]
We have $R\mu=0$, $LR=I-\mu\one\T$ and $PRP=A$. The cost to hit $y$
from $x$ has mean
\begin{equation}\label{eq:hit}
 g_y-R_{xy}=\tfrac12(\res_A(x,y)+g_y-g_x),\qquad
 \res_Z(x,y)=(e_x-e_y)\T Z(e_x-e_y).
\end{equation}
Indeed the column $g_y\one-Re_y$ vanishes at $y$ and applying $L$
gives $\mu$ off $y$. From $\mu$ the mean hitting cost is $g_y$.
The same identities hold for any common starting and charging law
when $R$ is centered using that law.

\subsection{Averaging the order}

For a target set $B$ of size $b_0\ge1$, write $v_{b_0},\ldots,v_1$ for
its members in order of discovery. We count backwards so that $m$
is the number of targets still unseen just before discovering $v_m$.
For $B=V$, $v_n$ is the starting state and $v_1$ is the last state
discovered. Let $T_x$ be the accumulated charge at the first visit
to $x$. The pathwise identity
\[
 T_{v_1}-\frac1{b_0}\sum_{x\in B}T_x
    =\sum_{m=2}^{b_0}\sum_{j<m}
           \frac{T_{v_j}-T_{v_m}}{m(m-1)}
\]
follows by collecting coefficients. At the discovery of $v_m$ the set
of remaining targets is known. Summing over that set before taking a
conditional expectation permits use of the strong Markov property
and \eqref{eq:hit}. Telescoping again on the $g$'s gives Goel's
identity \cite[Lemma 2.4(1)]{Goel} in our clock,
\begin{equation}\label{eq:targets}
 \E T_{v_1}=\frac12\left(\frac1{b_0}\sum_{x\in B}g_x+\E g_{v_1}\right)
       +\E\sum_{m=2}^{b_0}\sum_{j<m}
               \frac{\res_A(v_m,v_j)}{2m(m-1)} .
\end{equation}

The stationary discrete-time version also follows from Shmalo's
record identity \cite[Lemma 2.5]{ShmaloLarge}. Give the targets
independent exponential priorities of equal mean. Conditional on
the discovery order, the probability that $v_m$ and a specified
later target form a consecutive record pair is
$\int_0^1 u(1-u)^{m-2}\,\dd u=1/[m(m-1)]$. The auxiliary mean
terms cancel by $H_{b_0}=1+\sum_{m=2}^{b_0}1/m$.

Now take $B=V$ and write $\rankvec_m=e_{v_m}$ and
$S_m=\{v_1,\ldots,v_m\}$. For $m<n$ this is the set still unseen
immediately after discovering $v_{m+1}$. Both $v_n$ and $v_1$ have
law $\mu$.
For centered symmetric $Z$ put
\begin{equation}\label{eq:W}
 \ip WZ=\frac12\left(\frac{\tr Z}n+Z_{v_1v_1}\right)
          +\sum_{m=2}^n\sum_{j<m}\frac{\res_Z(v_m,v_j)}{2m(m-1)} .
\end{equation}
We can take $W$ centered by projecting on both sides. It is positive
definite on contrasts, and $\ip WP=H$. Expanding the two averages
of $g$ in \eqref{eq:targets} cancels the terms in $\mu\T A\mu$.
Thus $\gamma=\E\ip WA$.

For a set $S$ let $u_S=\one_S/|S|$ and
$P_S=\diag(\one_S)-|S|u_Su_S\T$, the projection onto contrasts
supported on $S$. At size $m<n$, the past means the walk through the
discovery of $v_{m+1}$. In particular $S=S_m$ is known. Write $p$ for
the conditional law of $v_m$. By \eqref{eq:flux},
$A(\rankvec_{m+1}-p)=P Z_S\rankvec_{m+1}$ is constant on $S$.
Consequently any vector $f=P_S f$ known from this past satisfies
\begin{equation}\label{eq:drift}
 \E[\rankvec_m\T f\mid\text{past}]
  =\E[(\rankvec_{m+1}-\rankvec_m)\T E f\mid\text{past}] .
\end{equation}
Indeed the $P$ part of $A=P+E$ contributes $-p\T f$.

\begin{lemma}\label{lem:order}
Set $a_2=0$ and
\[
 a_m=\frac{m(H_{m-1}-1)/(m-2)-1/2}{m-1}\quad(m\ge3),\qquad
 b=\frac{t}{n}\left(\frac12-a_n\right).
\]
For $2\le m<n$ define
\[
 f_m(Z)=P_{S_m}\left(a_m\diag(P_{S_m} ZP_{S_m})+
                     \frac b{m-1}\diag Z\right),\qquad
 K(Z)=\sum_{m=2}^{n-1}(\rankvec_{m+1}-\rankvec_m) f_m(Z)\T .
\]
Here $\diag$ of a matrix denotes its diagonal vector. For any fixed
symmetric centered $Z$ in site coordinates,
\begin{equation}\label{eq:average}
         \E\ip WZ=\frac Ht\tr Z-\E\ip E{K(Z)} .
\end{equation}
\end{lemma}

\begin{proof}
On a suffix $S$ of size $m$ the uniform-permutation mean of the
remaining double sum in \eqref{eq:W} is
$\Phi(S)=(H_m-1)\tr(P_S Z)/(m-1)$, with value zero at size one.
This uses $\sum_{\{i,j\}\subseteq S}\res_Z(i,j)=m\tr(P_S Z)$.
Add $\Phi(S\setminus\{v_m\})-\Phi(S)$ to the summand at size $m$,
summed over $j<m$. With $Z'=P_S ZP_S$ the summand is
$(Z'_{v_mv_m}+\tr Z'/m)/(2(m-1))$ and the trace after removal drops
by $mZ'_{v_mv_m}/(m-1)$. The result is
$-a_m\rankvec_m\T P_S\diag Z'$, also at $m=2$ where it vanishes.

The uniform mean of \eqref{eq:W} is $H\tr Z/t$. Beyond this mean,
the size-$n$ term and the endpoint in \eqref{eq:W} contribute together
$(1/2-a_n)(\mu-u_V)\T\diag Z$ in expectation. Telescoping
$u_{S_{m-1}}-u_{S_m}=-(\rankvec_m-u_{S_m})/(m-1)$ and using both
endpoint laws gives
\[
 \mu-u_V=-\frac tn\E\sum_{m=2}^{n-1}
                     \frac{\rankvec_m-u_{S_m}}{m-1}.
\]
Thus the entire correction is $-\E\sum_{m=2}^{n-1}\rankvec_m\T f_m(Z)$.
Apply \eqref{eq:drift}.
\end{proof}

\subsection{Two forms of the identity}
Put $X=L-P$, $Y=P-A=-E$. Then $\tr X=0$ and
\[
             XY=YX=X-Y=A+L-2P\succeq0 .
\]
For large orders we apply \eqref{eq:average} directly to $E$,
obtaining
\begin{equation}\label{eq:energy}
 \gamma-H=\frac Ht\tr E-\E\ip E{K(E)},\qquad
 \tr E=\sum_{\lambda>0}\frac{(1-\lambda)^2}{\lambda}
       \ge\frac{\|E\|_{\F}^2}{\|A\|_{\op}} ,
\end{equation}
where $\lambda$ runs over the positive eigenvalues of $L$ with
multiplicity. For small orders we use $E=XY-X$ and apply
\eqref{eq:average} to $X$. This gives
\begin{equation}\label{eq:quadratic}
              \gamma-H=\E\ip Y{WX-K(X)} .
\end{equation}
At $n=2$ the normalization forces $L=P$. At $n=3$ we have
$a_3=1/2$ and $b=0$, so $K=0$. Then \eqref{eq:energy} already gives
the claim with uniqueness.

\section{Two ways to avoid a vertex}\label{sec:avoid}

Throughout this section take a global minimum at trace $t$. Thus
\eqref{eq:circuit} holds and $\mu_i\le1/2$, since the events of being
first and last are disjoint for each vertex. If every $\mu_i\ge x$,
then $\cov\succeq xP$ by minimizing the sum of squared deviations over
the choice of center. In particular
\begin{equation}\label{eq:massgap}
             \lambda_2(L)\ge\sqrt{nx/H},
\end{equation}
where $\lambda_2$ is the least positive eigenvalue. We first estimate
$\mu_i$ by deleting excursions into $i$. We then change the rates
continuously to control the largest mean hitting cost $g_i$.

\subsection{The trace walk}

\begin{lemma}\label{lem:mass}
Fix $i$, write $d=d_i$, $p_j=c_{ij}/d$ for $j\ne i$ and
$r=\sum_{j\ne i}p_j^2$. In sums below $j,k$ exclude $i$, and sums over
$j\ne k$ are ordered. Put
\[
 \phi(z)=\int_0^1\log(1+uz)\,\dd u=(1+1/z)\log(1+z)-1,\qquad
 z_{jk}=\frac{d p_jp_k}{c_{jk}} .
\]
If $d_j\le D$ for all vertices, then with
$\Psi(x)=(1-x)\log((1-x)/x)$ we have
\begin{equation}\label{eq:mass}
 \Psi(\mu_i)\le H\,\mathcal B_i,\qquad
 \mathcal B_i=d+d\sum_{j\ne k}p_jp_k\phi(z_{jk})
       \le d[1+(1-r)\phi(2D/d)]\le\tfrac32 D\log 3 .
\end{equation}
\end{lemma}

\begin{proof}
Start from $\mu$ conditional on starting outside $i$. Erase time spent
at $i$ and stop the trace walk when it covers $V\setminus\{i\}$. At
$j$ excursions via $i$ returning at $k$ have rate
$w_{jk}=d p_jp_k$ in trace time. Those returning to $j$ are invisible
marks of rate $w_{jj}$. A visible jump $j\to k$ has rate
$c_{jk}+w_{jk}$. Conditional on the trace path with occupation times
$t_j$ and jump counts $N_{jk}$, the probability of no excursion is
\[
       \exp\left(-\sum_j w_{jj}t_j\right)
       \prod_{j\ne k}(1+w_{jk}/c_{jk})^{-N_{jk}} .
\]
This follows by competing exponential clocks, including the jump that
completes the cover. Both $\E t_j$ and $\E N_{jk}$ use the initial
law $\mu$ conditioned on starting outside $i$. Summing over visits
before the trace cover gives $\E N_{jk}=(c_{jk}+w_{jk})\E t_j$.
Coupling with the original walk gives
$(1-\mu_i)\E t_j\le\gamma$ by $G\mu=\gamma\one$. No excursion implies
that $i$ is last. Multiply by $1-\mu_i$ for the initial conditioning
and apply Jensen's inequality to the exponential. This gives
\[
 \Psi(\mu_i)\le\gamma\left(\sum_j w_{jj}+
       \sum_{j\ne k}(c_{jk}+w_{jk})\log(1+w_{jk}/c_{jk})\right)
       =\gamma\mathcal B_i .
\]
By \eqref{eq:circuit}, $c_{ij}c_{ik}\le(d_j+d_k)c_{jk}$, so
$z_{jk}\le2D/d$. The function $\phi$ is increasing and concave with
$\phi(0)=0$, so $d\phi(2D/d)$ is nondecreasing in $d$. This proves
the bounds.
\end{proof}

\subsection{A change of rates for a partial cover}

Choose $i$ maximizing $g_i$, and put
\[
 g=g_i,\quad
 g_*=\min\{g,\min_{x\ne i}(g-R_{xi})\},\quad
 D_\mu=\diag(\mu),\quad \rho=\|D_\mu^{1/2}R D_\mu^{1/2}\|_{\op}.
\]
Since $R$ is positive semidefinite, $|R_{xi}|\le g$.
The hitting costs give $g_*>0$. For $0\le z<1$ take
$\mathcal V_z=\{x:R_{xi}>zg\}$ and $B=V\setminus\mathcal V_z$.
Then $i\in\mathcal V_z$ and $B$ is nonempty since $\mu\T R e_i=0$.

\begin{lemma}\label{lem:tilt}
If $\rho<g_*$, then
\begin{equation}\label{eq:avoid}
 \mu(\mathcal V_z)\ge\frac12\exp\left\{-\frac{\gamma}{g(1-z)^2}
             \exp\left(\frac{\rho g}{g_*^2(1-\rho/g_*)}\right)\right\}.
\end{equation}
\end{lemma}

\begin{proof}
For $0\le u\le1$ let
\[
 \psi=\one-uRe_i/g,\quad D_\psi=\diag(\psi),\quad w=D_\psi\mu,\quad
 c^u_{xy}=\psi_x \psi_y c_{xy}.
\]
The vector $w$ is a probability. Write $L_u$ for the new Laplacian
and $\mathcal T(u)$ for the expected cost to cover $B$, starting from and
charging $w$. At $u=1$ omit the isolated vertex $i$.

First compare paths at $u=1$. On $V\setminus\{i\}$ use rates
$c_{xy} \psi_y/\psi_x$ and start with $w$. Their sum at $x$ is
$d_x-\mu_x/(g\psi_x)$, since $L\psi=(\mu-e_i)/g$. Up to the time $\sigma$
of covering $B$, the path density of the original process started from
$\mu$ and killed on hitting $i$, relative to this new process, is
\[
 \frac{1}{\psi_{X_\sigma}}\exp\left(-\frac1g
       \int_0^\sigma\frac{\mu_{X_a}}{\psi_{X_a}}\,\dd a\right).
\]
The jump ratios telescope to $\psi_{X_0}/\psi_{X_\sigma}$, cancelling the
initial factor $1/\psi_{X_0}$. The exponential is the ratio of holding
factors. This includes the covering jump and paths of length zero.
Multiplying the rates at $x$ by $\psi_x^2$ gives the network $c^1$,
dividing time there by $\psi_x^2$. Charging $w_x$ then shows that the
integral has mean $\mathcal T(1)$. Covering $B$ before hitting $i$ puts the
last vertex in $\mathcal V_z$. As $\max \psi\le2$, Jensen's inequality gives
\begin{equation}\label{eq:likelihood}
                      \mu(\mathcal V_z)\ge\tfrac12 e^{-\mathcal T(1)/g}.
\end{equation}

We next compare $\mathcal T(1)$ to $\mathcal T(0)$. For $u<1$ let
$R_u=(I-\one w\T)L_u^+(I-w\one\T)$. Use $p_J,Z_J$ for this network
and law. Direct multiplication gives
\[
              R_u p_J=(w\T Z_J w)\one-Z_Jw .
\]
This is constant on $J$, so $p_J\T R_u p_J=w\T Z_J w$ and the two
terms involving $\dot p_J$ in its derivative vanish. Indeed $\dot p_J$
is supported on $J$ and sums to zero. With $M_u=M_B(w)$ in the changing
network, inclusion-exclusion gives
\begin{equation}\label{eq:partial}
                 \mathcal T(u)=\ip{M_u}{R_u},\qquad
                 \dot{\mathcal T}(u)=\ip{M_u}{\dot R_u}.
\end{equation}
In addition to $M_u\succeq0$ we have
\begin{equation}\label{eq:diag}
 (M_u R_u)_{xx}=(M_u\one)_x(R_u)_{xx}
     +\sum_{y\ne x}(-(M_u)_{xy})\big((R_u)_{xx}-(R_u)_{yx}\big)\ge0
\end{equation}
by \eqref{eq:sign} and the hitting-cost interpretation.

Set $\mathcal A_u=D_\psi R_u D_\psi$. With componentwise division,
\[
 L_u=D_\psi N_u D_\psi,\qquad
 N_u=L-\frac ug\diag\big((\mu-e_i)/\psi\big),\qquad
 \mathcal A_u\mu=0,\qquad \mathcal A_u N_u=I-\psi\mu\T .
\]
Here $L\psi=u(\mu-e_i)/g$ gives the factorization. Thus
$\mathcal A_u$ inverts the compression of $N_u$ to the fixed space
$\mu^\perp$. Explicitly, for
a matrix $O$ whose columns form an orthonormal basis of that space,
$\mathcal A_u=O(O\T N_u O)^{-1}O\T$. Differentiating yields
$\dot{\mathcal A}_u=-\mathcal A_u\dot N_u \mathcal A_u$.
Since $(u/\psi_x)'=1/\psi_x^2$, undoing the factors $D_\psi$ gives
\begin{equation}\label{eq:derivative}
 \dot R_u=\Lambda_u R_u+R_u\Lambda_u+g^{-1} R_u(D_\mu-e_i e_i\T)R_u,\qquad
 \Lambda_u=\diag(Re_i/(g \psi)).
\end{equation}
On $B$ we have $(\Lambda_u)_{xx}\le z/(1-uz)$. Hence the first two terms
contribute at most $2z\mathcal T(u)/(1-uz)$ to \eqref{eq:partial} by
\eqref{eq:diag}.

At $u=0$ the compression formula says that $R$ inverts $L$ as a form
on $\mu^\perp$. It follows from the definition of $\rho$ that
$x\T D_\mu x\le\rho x\T Lx$ there, by taking the squared norm of
$D_\mu^{1/2}R^{1/2}$. Off $i$ we have $\psi_x\ge g_*/g$. The exceptional
coefficient at $i$ has favorable sign, so on $\mu^\perp$,
$N_u\succeq(1-\rho/g_*)L$. Testing at $\mathcal A_u x$ gives
$\mathcal A_u D_\mu \mathcal A_u\preceq \rho \mathcal A_u/(1-\rho/g_*)$. Also
\[
 D_\psi^{-1}(D_\mu-e_i e_i\T)D_\psi^{-1}\preceq(g/g_*)^2 D_\mu .
\]
Substitute these two bounds into the last term of
\eqref{eq:derivative} and pair with $M_u\succeq0$. We get
\[
 \dot{\mathcal T}(u)\le\left(\frac{2z}{1-uz}+
                   \frac{\rho g}{g_*^2(1-\rho/g_*)}\right)\mathcal T(u).
\]

The cost is continuous at $1$. In each system grounded on a nonempty
$J\subseteq B$, eliminate $i$. Its degree is of order $1-u$, and its
incident conductances and $w_i$ are also of order $1-u$. All Schur corrections
to matrix, source and constant cost tend to zero. The remaining
grounded matrix has an invertible limit by complete support, or is
empty. Integrating the differential inequality, using $\mathcal T(0)\le\gamma$
and then \eqref{eq:likelihood}, proves \eqref{eq:avoid}.
\end{proof}

\section{Large orders}\label{sec:large}

Our main step is the following statement at a \emph{single} order.
It requires no induction hypothesis.

\begin{proposition}\label{prop:large}
Suppose $\ell=\log n\ge1000$. At a global minimum, if
\begin{equation}\label{eq:ceiling}
                    s_i\le1+4/H\quad\text{for all }i ,
\end{equation}
then $L=P$.
\end{proposition}

Here is how the exponents enter the proof. Write $\tau=\|E\|_{\F}$.
First the trace walk gives $\mu_i\ge n^{-1.68}$, so
\eqref{eq:massgap} gives $\|A\|_{\op}\le n^{.35}$.
The positive term in \eqref{eq:energy} is therefore at least
$H n^{-1.35}\tau^2$. The change of rates bounds the entries of $R$.
With these bounds we show that any given pair survives among the
last $m$ discoveries with probability at most $3000(m/n)^{1.45}$.

We next separate a nonnegative square by conditioning on the past
just before each search for a new vertex. Summation by parts converts the pair
bound into a loss of order $n^{-1.45}\tau^2$. The starting vertex
contributes a boundary term of order $H^{3/2}n^{-3/2}\tau^2$.
Both exponents $1.45$ and $3/2$ exceed $1+.35$, so the positive
term dominates even for arbitrarily small $\tau>0$. Finally,
Section~\ref{sec:descent} removes \eqref{eq:ceiling} by descent.
Terminating decimals are exact rationals. Recall that
$\ell\le H\le\ell+1$.

\subsection{Bounds for the inverse}

By \eqref{eq:degree}, $d_i\le1.004$ and $\lambda_{\max}(L)<2$.
The diagonal of \eqref{eq:circuit} and $\mu_i\le1/2$ give
$\mu_{\max}\le 3H/n$. Multiplying the variance inequality on both
sides by $R$ gives
\[
 R D_\mu R\preceq\frac Hn(I-\one\mu\T)(I-\mu\one\T).
\]
Testing at $e_i$ and, separately, multiplying on both sides by
$D_\mu^{1/2}$ gives
\begin{equation}\label{eq:rho}
       \sum_x\mu_x R_{xi}^2\le 2H/n,\qquad
       \rho^2\le H\mu_{\max}/n,\qquad \rho\le 2H/n .
\end{equation}
For the norm bound use
$D_\mu^{1/2}(I-\one\mu\T)=(I-\sqrt\mu\sqrt\mu\T)D_\mu^{1/2}$,
where the square root of the probability vector is entrywise.

We also have a coarse bound on the full inverse. In
\eqref{eq:mass} use the looser degree bound $D=1+4/H$. Then
$H\mathcal B_i\le (H+4)(3/2)\log 3<1.66\ell$.
At $x=n^{-1.68}$, $\Psi(x)>1.67\ell$ by $\log(1-x)\ge-2x$.
Since $\Psi$ decreases on $(0,1/2]$, \eqref{eq:massgap} yields
\begin{equation}\label{eq:op}
           \mu_i\ge n^{-1.68},\qquad
           \|A\|_{\op}\le\sqrt{H n^{.68}}\le n^{.35}.
\end{equation}

Take $i,g,g_*$ as in Lemma~\ref{lem:tilt}. By trace
Cauchy--Schwarz, $\tr R\ge\tr A\ge t$, so $t/n\le g\le\gamma$.
For $x\ne i$, maximality gives
\[
 g-R_{xi}\ge\tfrac12\res_A(x,i)\ge1/\lambda_{\max}(L).
\]
Thus $g_*\ge1/2$. With the threshold $1/H$, \eqref{eq:rho} gives
$\mu(\mathcal V_{1/H})\le8H^3/n$, while the inner exponent in \eqref{eq:avoid}
is at most $16H^2/n$. Taking logarithms yields
\begin{equation}\label{eq:gmax}
 g\le\frac{H\exp(16H^2/n)}
          {(1-1/H)^2(\ell-\log(16H^3))}<1.028 .
\end{equation}
Indeed $16H^2/n\le H^{-2}$, and an upper bound is
\[
 (1+2/H^2)(1-1/H)^{-2}
    \left(1-\frac{1+\log16+3\log H}{H}\right)^{-1}.
\]
Each factor decreases for $H\ge1000$, and at $1000$ one can use
$\log16<2.78$ and $\log1000<6.91$.

In the $A$ inner product on contrasts project $e_x-\mu$ onto $Le_x$.
The latter has squared norm $d_x$ and its inner products with
$e_x-\mu$ and $e_y-\mu$ for $y\ne x$ are $1-\mu_x$ and $-\mu_x$.
Cauchy--Schwarz on the residual gives
\begin{equation}\label{eq:projection}
 .995\le\frac{(1-\mu_x)^2}{d_x}\le g_x,\qquad
 \left|R_{xy}+\frac{(1-\mu_x)\mu_x}{d_x}\right|
   \le\sqrt{\left(g_x-\frac{(1-\mu_x)^2}{d_x}\right)g_y}.
\end{equation}
The first bound uses $d_x\le1.004$ and $\mu_x\le3H/n$.
In particular $R_{xy}\le\sqrt{.033\cdot1.028}<.185$ off the diagonal.

For a lower bound, set $a=H^2$. The minimum principle implies that
$(L+aD_\mu)^{-1}$ is entrywise nonnegative. Subtracting $\one\one\T/a$
gives the inverse of the compression to $\mu^\perp$, extended to
annihilate $\mu$, as is seen by multiplying on the right by
$L+aD_\mu$. On that space $L\preceq L+aD_\mu\preceq(1+a\rho)L$,
as in the proof of Lemma~\ref{lem:tilt}. Thus
\[
 0\preceq R-\left((L+aD_\mu)^{-1}-\one\one\T/a\right)\preceq a\rho R.
\]
Cauchy--Schwarz bounds each entry of the difference in modulus by
$a\rho g$. In particular $R_{xy}\ge-1/a-a\rho g>-.001$ by
\eqref{eq:rho} and \eqref{eq:gmax}. Together the bounds give
\begin{equation}\label{eq:entries}
 .995\le g_x\le1.028,\qquad
 -.001\le R_{xy}\le.185\quad(x\ne y).
\end{equation}
In particular
\begin{equation}\label{eq:diagbound}
                1/2\le 1+E_{xx}=A_{xx}+1/n\le2 .
\end{equation}
For the lower bound use $A_{xx}d_x\ge(1-1/n)^2$. For the upper bound
use $A=PRP$, the row means of $R$ being at least $-.001$ and its
grand mean at most $.185+1.028/n$.

For $x\notin S$ and $m=|S|\ge100$, the upper bound improves to
\begin{equation}\label{eq:meanR}
                   -.001\le e_x\T R u_S\le.045 .
\end{equation}
Indeed, $\tr(P_S A)\tr(P_S L)\ge(m-1)^2$ by Cauchy--Schwarz applied
to $A^{1/2}P_S,L^{1/2}P_S$, and $\tr(P_S L)\le1.004m$. Hence
\[
 u_S\T R u_S=\avg_{y\in S}g_y-\tr(P_S A)/m
              \le1.028-.99^2/1.004 .
\]
Apply the projection in \eqref{eq:projection} against $u_S-\mu$,
dropping the nonpositive projection term. The upper bound is
$\sqrt{.033(1.028-.99^2/1.004)}<.045$.

\subsection{Two late discoveries}

\begin{lemma}\label{lem:pair}
Under the assumptions of Proposition~\ref{prop:large}, for any fixed
pair $I$ of distinct vertices and $2\le k\le n$,
\begin{equation}\label{eq:pair}
                 \Prob(I\subseteq S_k)\le3000(k/n)^{1.45}.
\end{equation}
\end{lemma}

\begin{proof}
Let $\chi_m$ indicate $I\subseteq S_m$. For $m<n$ put
\[
 \Phi_I(S,x)=\sum_{y\in I}R_{yx}-2u_S\T R e_x,\quad
 c_*=1.215,\quad \Theta_m=\E[\chi_m(c_*-\Phi_I(S_m,v_{m+1}))].
\]
For $2\le m<n$ write $S=S_m$, $j=v_m$, $x_0=v_{m+1}$ and let $p$ be
the conditional law of $j$ given the past. On $\chi_m=1$ the
conditional mean of $\Phi_I(S,j)$ is $\Phi_I(S,x_0)$, since
$R(e_{x_0}-p)$ is constant on $S$ by the voltage argument for
\eqref{eq:drift}.
Put $v=u_{S\setminus\{j\}}\T R e_j$ and $\Delta_j=g_j-v$. The mean on
$S$ is $v+\Delta_j/m$. Replacing it by $v$ and removing paths with
$j\in I$ gives the exact recursion
\[
 \Theta_{m-1}=\Theta_m-\frac2m\E[\chi_m\Delta_j]
    +\E\left[\chi_m\one_{\{j\in I\}}
                    \left(\sum_{x\in I}R_{xj}-2v-c_*\right)\right].
\]
The last term is nonpositive by \eqref{eq:entries}, since
$1.028+.185+.002=c_*$. For $m\ge101$, \eqref{eq:meanR} gives
$\Delta_j\ge.950$. For $m\ge100$ we have
$.84\le c_*-\Phi_I(S,x_0)\le1.307$ on survival by the same two bounds.
Hence $\Theta_{m-1}\le(1-1.45/m)\Theta_m$ for $m\ge101$, using
$1.9/1.307>1.45$. Starting with $\Theta_{n-1}\le1.307$ and stopping at
$k'=\max(k,100)$ for $k<n$ gives
\[
 \Prob(I\subseteq S_k)\le\frac{1.307}{.84}
       \left(\frac{k'+1}{n}\right)^{1.45}
\]
by $\sum_{m=k'+1}^{n-1}1/m\ge\log(n/(k'+1))$. This suffices since
$(1.307/.84)101^{1.45}<3000$, and $k=n$ is immediate.
\end{proof}

\subsection{The diagonal square}\label{sec:square}

We now estimate the second term in \eqref{eq:energy}. The key is to
separate the mean diagonal on the remaining set before applying any
absolute bounds. The fluctuations around that mean then contribute
a positive square.

Write $z=\diag E$ for the diagonal vector and $F=E-\diag z$ for the
off-diagonal part. For $S=S_m$ and $j=v_m$ put
\[
 \begin{gathered}
 z^{(m)}=P_S z,\qquad \delta_m=z^{(m)}_j,\qquad
 r^{(m)}=P_S F\one_S,\qquad \sigma_m=1+u_S\T z,\\
 U_m=\sum_{i\in S}F_{ij}^2,\qquad
 B_m=\sum_{i,k\in S}F_{ik}^2=2\sum_{k=1}^m U_k .
 \end{gathered}
\]
In particular $U_1=0$ and $1/2\le\sigma_m\le2$ by
\eqref{eq:diagbound}. For $2\le m<n$, expanding the projection in
Lemma~\ref{lem:order} gives
\begin{equation}\label{eq:coef}
 \begin{gathered}
 f_m(E)=\alpha_m z^{(m)}-q_m r^{(m)},\qquad
 \alpha_m=\frac{H_m-3/2+b}{m-1},\qquad q_m=\frac{2a_m}{m},\\
 \zeta_m=f_m(E)/\sigma_m,\qquad \zeta_1=0 .
 \end{gathered}
\end{equation}
Indeed $P_S\diag(P_S E P_S)=P_S(z-2E u_S)$.

Write $\E_m$ for expectation given the walk through the discovery
of $v_{m+1}$. The set $S_m$ and hence $\sigma_m$ are then known.
In \eqref{eq:drift} applied to $f_m(E)$ the diagonal contribution on
the right is $-z_j f_m(E)_j$, since $v_{m+1}\notin S_m$.
Write $z_j=\sigma_m-1+\delta_m$ and move the mean term to the left.
Dividing by $\sigma_m$ gives
\[
 -\E_m[f_m(E)_j]
    =\E_m\left[\delta_m(\zeta_m)_j+
         (F_{\cdot j}-F_{\cdot v_{m+1}})\T\zeta_m\right].
\]
Now take expectations and use
$\E\ip E{K(E)}=\E\sum_m f_m(E)_{v_m}$. Collecting columns of $F$ gives
\begin{equation}\label{eq:square}
 \begin{split}
 -\E\ip E{K(E)}=\E\bigg[&
  \sum_{m=2}^{n-1}\left(
    \frac{\alpha_m}{\sigma_m}\delta_m^2
    -\frac{q_m}{\sigma_m}\delta_m r^{(m)}_{v_m}
    + F_{\cdot v_m}\T(\zeta_m-\zeta_{m-1})\right)\\
    &\hspace{20mm}{}-F_{\cdot v_n}\T \zeta_{n-1}\bigg].
 \end{split}
\end{equation}
The differences of the $\zeta_m$ arise only after the conditional
expectation has been taken at each size.

\begin{lemma}\label{lem:square}
Under the assumptions of Proposition~\ref{prop:large}, put $\omega_m=H_m/m$.
The expression inside the expectation on the right of
\eqref{eq:square} is at least
\begin{equation}\label{eq:error}
       -10^{16}\sum_{m=2}^{n-1}\frac{\omega_m}{m}U_m
       -10^4\frac Hn \tau\sqrt{U_n}
\end{equation}
on every discovery order.
\end{lemma}

\begin{proof}
We give explicit bounds to keep the estimate uniform in $\tau$. Here
$1/4\le b\le1/2$ by its definition and $a_n\le2H/t$. Write
$\Delta x_m=x_m-x_{m-1}$ for $m\ge3$. From \eqref{eq:coef},
\[
 \omega_m/6\le \alpha_m\le2\omega_m,\qquad 0\le q_m\le12\omega_m/m,\qquad
 |\Delta \alpha_m|\le10\omega_m/m,\qquad |\Delta q_m|\le100\omega_m/m^2 .
\]
For the first difference use $H_m-H_{m-1}=1/m$. For the second,
$q_2=0$, $q_3=1/3$, and for $m\ge4$ subtract consecutive terms of
$q_m=2(H_{m-1}-1)/((m-1)(m-2))-1/(m(m-1))$. This bounds the absolute
difference by
\[
 \frac{2}{(m-1)^2(m-2)}+
 \frac{4(H_{m-2}-1)}{(m-1)(m-2)(m-3)}+
 \frac{2}{m(m-1)(m-2)} .
\]
Since $|\Delta\sigma_m|=|\delta_m|/(m-1)\le3/m$, the difference bounds
for $\alpha_m/\sigma_m$ and $q_m/\sigma_m$ are respectively
$500\omega_m/m$ and $5000\omega_m/m^2$.

For the centered vectors we have
\[
 |r^{(m)}_j|^2\le2mU_m+2B_m,\qquad
 \|r^{(m)}\|\le\sqrt{mB_m},\qquad
 \|z^{(m)}\|^2=\sum_{k=2}^m\frac{k}{k-1}\delta_k^2 .
\]
The first two follow by Cauchy--Schwarz on the row sum and the
overall mean. The last follows by subtracting the sums of centered
squares before and after one removal. On the retained coordinates
$S_{m-1}$ the change in $z^{(m)}$ has norm
$|\delta_m|/\sqrt{m-1}$. The change in $r^{(m)}$ has norm at most
$\sqrt{U_m}+|r^{(m)}_j|/\sqrt{m-1}$, by projecting the lost column
and adjusting the mean of the old vector. Therefore, using
$\omega_{m-1}\le2\omega_m$,
\begin{equation}\label{eq:retained}
 \|(\zeta_m-\zeta_{m-1})_{S_{m-1}}\|\le10^4 \omega_m
  \left(\frac{\|z^{(m)}\|}m+\frac{|\delta_m|}{\sqrt m}
       +\frac{\sqrt{B_m}}{m^{3/2}}+\frac{\sqrt{U_m}}m\right).
\end{equation}
At $m=2$ this follows directly from $q_2=0$. The lost coordinate
does not enter the column pairing since $F_{jj}=0$. Also
$\|\zeta_{n-1}\|\le10^4 H\tau/n$ by \eqref{eq:coef}, since
$\|z^{(n-1)}\|\le \tau$ and $\|r^{(n-1)}\|\le\sqrt n \tau$.

Put $S_0=\sum_{m=2}^{n-1}\omega_m\delta_m^2$ and
$T_0=\sum_{m=2}^{n-1}(\omega_m/m)U_m$. Interchanging sums gives
\[
 \sum_{m=2}^{n-1}\frac{\omega_m}m\|z^{(m)}\|^2\le10 S_0,\qquad
 \sum_{m=2}^{n-1}\frac{\omega_m}{m^2}B_m\le10 T_0 .
\]
Indeed $\sum_{m\ge k}H_m/m^2\le5H_k/k$ by summing
$H_m\le H_k+\log(m/k)$ against $m^{-2}$ and comparing with the
integral. An extra $1/m$ costs at most $1/k$. Multiply
\eqref{eq:retained} by $\sqrt{U_m}$ and sum by Cauchy--Schwarz.
The four terms, apart from $10^4$, cost at most
$\sqrt{10 S_0T_0},\sqrt{S_0T_0},\sqrt{10}T_0,T_0$, respectively.
The mixed diagonal term costs at most
$24\sqrt{S_0}\sqrt{2T_0+20T_0}$ by the bound on $r^{(m)}_j$.
The positive terms contribute at least $S_0/12$. Completing the
square in
$S_0/12-10^6(\sqrt{S_0T_0}+T_0)$ and using the bound on $\zeta_{n-1}$
proves \eqref{eq:error}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:large}]
Since $F$ has zero diagonal, Lemma~\ref{lem:pair} gives
\[
 \E B_m=\sum_{i\ne j} F_{ij}^2\Prob(\{i,j\}\subseteq S_m)
       \le3000(m/n)^{1.45}\tau^2 .
\]
For $a_m^*=H_m/m^2$ we have
$0\le a_m^*-a_{m+1}^*\le2H_m/m^3$. Extend the nonnegative sum
defining $T_0$ in the preceding proof through $n$. Summation by parts
with $2U_m=B_m-B_{m-1}$ gives
\[
 \E T_0\le \tfrac12 a_n^* \tau^2+
       3000 n^{-1.45} \tau^2\sum_{m=2}^{n-1}H_m m^{-1.55}
       \le 10^5 n^{-1.45}\tau^2 .
\]
For the last inequality use $H_m\le1+\log m$ and
$\int_1^\infty(1+\log x)x^{-3/2}\,\dd x=6$.
Also $\E U_n\le(3H/n)\tau^2$ by the starting law. Combining
\eqref{eq:energy}, \eqref{eq:op}, \eqref{eq:square} and
Lemma~\ref{lem:square} gives
\[
 \gamma-H\ge \tau^2\left(
       \frac{H}{t n^{.35}}-10^{21}n^{-1.45}
       -10^4\frac Hn\sqrt{\frac{3H}{n}}\right).
\]
Relative to the first term in parentheses the losses sum to at most
$10^{21}n^{-.10}/H+10^4\sqrt{3H}\,n^{-.15}<1$.
Indeed use $H\ge1000$ in the denominator and $H\le1+\ell$ in
the numerator, after which both bounds decrease for $\ell\ge1000$.
Since $\gamma\le H$, we have $\tau=0$ and $L=P$.
\end{proof}

\subsection{Descent without a base case}\label{sec:descent}

By \eqref{eq:inductcap} and Proposition~\ref{prop:large}, the first
order at which the network bound or its uniqueness fails, if any,
must have $\log n<1000$. To obtain an unconditional result at large
orders we need a bound that holds even after a possible first failure.
We use
\begin{equation}\label{eq:coarse}
                 H/3\le\gamma_n\le H\qquad(\log n\ge1000).
\end{equation}
At least $n/5$ vertices have degree at most $5/4$ by the trace.
For two distinct such vertices
\[
 \res_A(i,j)\ge\frac4{d_i+d_j+2c_{ij}}\ge\frac45
\]
by Cauchy--Schwarz. Apply \eqref{eq:targets} to the set of these
vertices, of size $m$. The two endpoint terms are nonnegative,
and the resistance sum gives at least $(2/5)(H_m-1)\ge H/3$,
using $m\ge n/5$ and $H\le1+\log n$. This proves \eqref{eq:coarse}.

If a nonuniform minimum exists at order $m$ with $\log m\ge1000$,
Proposition~\ref{prop:large} gives some $s_i>1+4/H_{m-1}$. By
\eqref{eq:delete},
\begin{equation}\label{eq:descent}
 \gamma_{m-1}<
 \left(1-\frac4{(m-2)H_{m-1}}\right)\gamma_m
 <\left(\frac{H_{m-2}}{H_{m-1}}\right)^4\gamma_m .
\end{equation}
The last inequality uses $(1-x)^4\ge1-4x$ at
$x=1/((m-1)H_{m-1})$. Even if the original minimum ties the uniform
one, the next minimum is strictly below uniform.

Suppose $\log n\ge2000$ and there is a nonuniform minimum. Iterate
\eqref{eq:descent} down to $k=\lceil\sqrt n\rceil$, taking a new
global minimum at every order. All these orders have logarithm at
least $1000$, and
\[
 \frac{\gamma_k}{H_{k-1}}<
       \left(\frac{H_{k-1}}{H_{n-1}}\right)^3
       \le\left(\frac{\tfrac12\log n+2}{\log n}\right)^3<\frac13 .
\]
This contradicts \eqref{eq:coarse} and proves the large-order
assertion for networks.

\section{Small orders and the quadratic form}\label{sec:finite}

We now use induction, starting with $n=2,3$ as proved in
Section~\ref{sec:order}. Suppose $4\le n\le36$ and
$\gamma_{n-1}=H_{t-1}$. Fix a global minimum at order $n$. By
\eqref{eq:inductcap} and \eqref{eq:degree} we can use
\begin{equation}\label{eq:smallcap}
 f=1/t,\qquad s=1+(1-f)/H,\qquad D=st/n,\qquad
 s_i\le s,\quad d_i\le D .
\end{equation}
For each order Table~\ref{tab:intervals} specifies two rational
numbers $h,k$. We prove that every nonzero eigenvalue of $L$ belongs
to $[\lambda_*,h]$ with $\lambda_*=h/k$. We first describe how the
certificate uses this information.

\subsection{Terms with controlled expectation}

Use rank coordinates, so $e_m$ now denotes the unit vector at rank
$m$, $S_m=\{1,\ldots,m\}$ and $n$ is the starting rank. The
matrices $W$ and the map $K$ of Section~\ref{sec:order} have the
same formula in these coordinates on every path. Allow $X,Y$ to be
arbitrary centered symmetric matrices, subject only to $\tr X=0$.
Call the inputs $X=L-P$, $Y=P-A$ in the random rank coordinates
the network inputs. Start with the quadratic form
\[
                     \score_0(X,Y)=\ip Y{WX-K(X)} .
\]
Its expectation on network inputs is $\gamma-H$ by
\eqref{eq:quadratic}. We make three additions.

\paragraph{Endpoints.}
For $(U,V)=(X,X),(Y,Y),(X,Y)$ take arbitrary multiples of
\begin{equation}\label{eq:endpoints}
          (UV)_{nn}-(UV)_{11},\qquad U_{nn}V_{nn}-U_{11}V_{11}.
\end{equation}
These have mean zero because the two endpoints have the same law.

\paragraph{Conditional identities.}
For scalars $c_{mj}'$, $2\le m<n$ and $m\le j\le n$, set
\[
 F_m(V)=P_{S_m}\left(c_{mm}'\diag V+
                 \sum_{j=m+1}^n c_{mj}' V e_j\right),\qquad
 N(V)=\sum_{m=2}^{n-1}(e_{m+1}-e_m)F_m(V)\T .
\]
Let $J$ be the symmetric representative of the linear functional
$\ip JV=-\sum_{m=2}^{n-1}e_m\T F_m(V)$ on symmetric matrices.
Add
\begin{equation}\label{eq:predict}
           \ip Y{JX-N(X)}+\ip Y{N(Y)} .
\end{equation}
For network inputs write $Z_0=XY=YX=X-Y$. Since $e_{m+1}\T F_m(Z_0)=0$,
\eqref{eq:predict} becomes
$\sum_m(e_{m+1}-e_m)\T A F_m(Z_0)$.
In site coordinates $F_m(Z_0)$ uses only the remaining set and the
already discovered vertices of ranks $j>m$. It is centered on that
set, so the constant-voltage argument for \eqref{eq:drift} makes
each term have conditional mean zero.

\paragraph{Variance.}
Add a nonnegative multiple of
\begin{equation}\label{eq:varadd}
               \|Y(e_n-e_1)\|^2-\frac{4H}{n}\|X\|_{\F}^2 .
\end{equation}
This has nonpositive mean. Indeed, subtracting the common endpoint
mean in site coordinates and using
$\|a-b\|^2\le2\|a\|^2+2\|b\|^2$ gives
\[
 \E\|Y(e_n-e_1)\|^2\le4\tr(Y^2\cov)
       \le(4H/n)\|LY\|_{\F}^2=(4H/n)\|X\|_{\F}^2 ,
\]
where the trace uses site coordinates and \eqref{eq:circuit}.
This does not require independence of the endpoints.

\subsection{A sufficient test}

Let $\score$ be the resulting form. For a real matrix $Z$, require
$Z+Z\T$ to be positive definite on contrasts and require the form
\begin{equation}\label{eq:form}
 \mathcal L(X,Y)=(\lambda_*+h)\big(\score(X,Y)-\ip Y{ZX}\big)
                         +\ip Z{X^2+\lambda_* hY^2}
\end{equation}
to be positive definite on the indicated space of pairs. No symmetry
of $Z$ is required. On network inputs the spectral interval gives
\[
                   (\lambda_*+h)XY-X^2-\lambda_* hY^2\succeq0 ,
\]
since the eigenvalue on a mode of eigenvalue $\lambda>0$ of $L$ is
$(1-1/\lambda)^2(\lambda-\lambda_*)(h-\lambda)$. The matrix vanishes on
constants. Also $\ip Y{ZX}=\ip Z{YX}=\ip Z{XY}$ on these inputs.
Thus $(\lambda_*+h)\score\ge\mathcal L$ on each discovery order. If $L\ne P$
the right side is strictly positive on every order, whereas
$\E\score\le\gamma-H\le0$. This contradiction proves the induction
step once the interval and the two definiteness tests are established.
In particular one matrix on rank coordinates suffices for all
labelings and all choices of conductances.

\section{Certifying the spectral intervals}\label{sec:interval}

\begin{table}[!htb]
\centering
\caption{Spectral intervals $[h/k,h]$. All entries are exact.}
\label{tab:intervals}
\smallskip
\begin{tabular}{@{}rrr@{\hspace{2.4em}}rrr@{\hspace{2.4em}}rrr@{}}
\toprule
$n$ & $h$ & $k$ & $n$ & $h$ & $k$ & $n$ & $h$ & $k$\\
\midrule
4 & 1.7700 & 16.00 & 15 & 1.7650 & 28.00 & 26 & 1.7380 & 21.60 \\
5 & 1.7700 & 11.00 & 16 & 1.7550 & 20.00 & 27 & 1.7370 & 20.40 \\
6 & 1.7440 & 10.00 & 17 & 1.7530 & 21.00 & 28 & 1.7360 & 19.90 \\
7 & 1.7600 & 14.00 & 18 & 1.7510 & 22.00 & 29 & 1.7340 & 19.40 \\
8 & 1.7602 & 15.26 & 19 & 1.7490 & 23.00 & 30 & 1.7330 & 18.80 \\
9 & 1.7626 & 17.85 & 20 & 1.7470 & 22.00 & 31 & 1.7280 & 19.60 \\
10 & 1.7632 & 20.95 & 21 & 1.7450 & 18.00 & 32 & 1.7270 & 19.40 \\
11 & 1.7628 & 23.71 & 22 & 1.7430 & 18.00 & 33 & 1.7251 & 19.20 \\
12 & 1.7650 & 21.00 & 23 & 1.7430 & 21.00 & 34 & 1.7237 & 18.65 \\
13 & 1.7650 & 23.00 & 24 & 1.7410 & 22.00 & 35 & 1.7224 & 18.75 \\
14 & 1.7650 & 26.00 & 25 & 1.7400 & 22.20 & 36 & 1.7174 & 18.58 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The upper endpoint and the diameter estimate}

Keep \eqref{eq:smallcap}. For any unit contrast eigenvector $u$ with
eigenvalue $\lambda$, let $s_j'=nd_j/t$. Center the $t$ conductances
out of $j$ and the $t$ coordinates of $u$ other than $u_j$. Their
inner product is $(s_j'-\lambda)u_j$ by the eigenvalue equation.
The first squared norm is $\sum_{k\ne j}c_{jk}^2-d_j^2/t\le d_j(s-s_j')$,
and the second is $1-(n/t)u_j^2$. Cauchy--Schwarz and rearrangement give
\begin{equation}\label{eq:localdegree}
 D-d_j\ge(s-2\lambda+\lambda^2/s_j')u_j^2
            \ge\frac{(s-\lambda)^2}{s}u_j^2 .
\end{equation}
Since $L^2$ is a Laplacian, bounding each squared edge difference by
twice the sum of the two squares gives
$\lambda^2\le 2\sum_j(L^2)_{jj}u_j^2\le2s\sum_j d_j u_j^2$.
Now $\sum_j u_j^4\ge1/n$, so an upper bound $h$ follows whenever
\begin{equation}\label{eq:upper}
             h>s,\qquad h^2\ge2s\big(D-(h-s)^2/(ns)\big).
\end{equation}
Indeed $\lambda>h$ would violate the resulting bound on $\lambda^2$.

Take $\lambda=\lambda_2(L)$. By \eqref{eq:hit} and $G\mu=\gamma\one$,
the resistance of any pair is at most $2\gamma\le2H$. On the other
hand the spectral expansion gives, for $i\ne j$,
\[
 \res_A(i,j)\ge 2/h+(1/\lambda-1/h)(u_i-u_j)^2 .
\]
The squared range of $u$ is at least $n/\lfloor n^2/4\rfloor$.
Indeed the sum of squared deviations from the mean is convex on the
box with the given extrema. At a corner with $a$ coordinates at one
endpoint it equals $a(n-a)/n$ times the squared range. Thus
$\lambda\ge h/k$ follows if
\begin{equation}\label{eq:diam}
             k\ge 1+\frac{2\lfloor n^2/4\rfloor}{n}(hH-1).
\end{equation}
This suffices through order eleven.

\subsection{Using the triangles through a vertex}

For $12\le n\le36$ we refine Lemma~\ref{lem:mass}. At $i$ use
$d,p_j,r,z_{jk}$ as there and put $v=\sum_j p_j d_j$.
In particular $r\ge f$ and $d(1+r)\le s$. For $z_0>0$ the tangent
bound $\phi(z)\le A_0+B_0 z$ gives
\begin{equation}\label{eq:tangent}
 \begin{aligned}
 A_0&=(1+2/z_0)\log(1+z_0)-2,&
 B_0&=(z_0-\log(1+z_0))/z_0^2,\\
 \mathcal B_i&\le d[1+A_0(1-r)]+B_0 \mathcal G_i,&
 \mathcal G_i&=d\sum_{j\ne k}p_jp_k z_{jk}.
 \end{aligned}
\end{equation}
Use the following three sums over edges outside $i$,
\[
 T=\sum_{j<k}c_{jk}(\sqrt{p_j}-\sqrt{p_k})^2,\quad
 V_0=\sum_{j<k}c_{jk}(p_j-p_k)^2,\quad
 E_0=\sum_{j<k}c_{jk}\frac{(p_j-p_k)^2}{p_jp_k}.
\]

\begin{lemma}\label{lem:triangle}
With $m_0=(t-2d)/2$ we have
\begin{equation}\label{eq:tri}
 \mathcal G_i\le v+dr(1-2r)+T-\tfrac32 V_0,\qquad
 T^2\le V_0 F_0^2,\qquad F_0^2=\frac{E_0}{(\sqrt{4+E_0/m_0}+2)^2}.
\end{equation}
\end{lemma}

\begin{proof}
By $(L^2)_{jk}<0$ we have
\[
 d z_{jk}+\sum_{a\notin\{i,j,k\}}\frac{c_{ja}c_{ka}}{c_{jk}}
 \le d_j+d_k .
\]
Multiply by $p_jp_k$ and sum over ordered pairs. In the triple sum,
hold $j$ fixed and pair the two choices interchanging $k,a$. Their
sum is at least $2p_j\sqrt{p_kp_a}\,c_{ka}$ by the arithmetic-geometric
mean inequality. Thus the triple sum is at least
\[
 \sum_{k\ne a}\sqrt{p_kp_a}\,c_{ka}(1-p_k-p_a)
 \ge v-dr-T-2\sum_j p_j^2d_j+2d\sum_j p_j^3+\tfrac32 V_0 .
\]
Here the sum without the factor $1-p_k-p_a$ is $v-dr-T$.
For the subtracted part use
$\sqrt{xy}(x+y)\le x^2+y^2-\tfrac34(x-y)^2$, whose slack is
$((x+y)/2-\sqrt{xy})^2$. The summed right side is
$2v-2\sum_j p_j^2d_j$. Subtract and use $\sum_j p_j^3\ge r^2$ to get
the first inequality of \eqref{eq:tri}.

On each edge put $a=(p_j-p_k)^2/(p_jp_k)$. Then
\[
 (\sqrt{p_j}-\sqrt{p_k})^2
       =|p_j-p_k|\frac{\sqrt a}{\sqrt{4+a}+2}.
\]
The function $a/(\sqrt{4+a}+2)^2=1-4/(\sqrt{4+a}+2)$ is increasing
and concave on $[0,\infty)$. Apply Cauchy--Schwarz and then Jensen's
inequality with total edge weight $\sum_{j<k}c_{jk}=m_0$.
\end{proof}

The quantity $F_0^2$ increases in both $E_0$ and $m_0$. Given upper
bounds $\widehat V,\widehat F^2$ for $V_0,F_0^2$, maximize the remaining
one-variable expression in \eqref{eq:tri} to get
\begin{equation}\label{eq:max}
 T-\tfrac32 V_0\le\sqrt{\widehat F^2 z}-\tfrac32 z,\qquad
                    z=\min(\widehat V,\widehat F^2/9).
\end{equation}

To bound the inputs, let $S=V\setminus\{i\}$, $p'=p-f\one_S$ on $S$
and $U=(p')\T L_{SS}p'\le h(r-f)$. Using $L_{SS}\one_S=d p$ we get
\[
 p\T L_{SS}p=U+d(2fr-f^2)=V_0+d\sum_j p_j^3,\qquad
 V_0\le U-d(r-f)^2 .
\]
The vector $b_0=dp+L_{SS}p=-(L^2)_{Si}/d$ is nonnegative.
Its sum is $d(1+r)$ and $b_0\T p=d(r+2fr-f^2)+U$. Pairing opposite
orientations of edges outside $i$ gives
\[
                 \sum_j (b_0)_j/p_j=nd-E_0 .
\]
Indeed $dp$ contributes $td$,
the edges to $i$ contribute $d$, and each internal edge contributes
$c_{jk}(2-p_j/p_k-p_k/p_j)$. Weighted Cauchy--Schwarz now gives
\begin{equation}\label{eq:Ebound}
 E_0\le nd-\frac{d^2(1+r)^2}{d(r+2fr-f^2)+U}.
\end{equation}
Finally, centering $p$ and the vector of the other degrees, whose
sum of squares is at most $D(t-d)$, gives
\begin{equation}\label{eq:vbound}
 v\le\min\left(D,1-d/t+\sqrt{(r-f)(t-d)(D-1+d/t)}\right).
\end{equation}

\subsection{Retaining a coordinate of the eigenvector}

Suppose for contradiction that $\lambda=\lambda_2(L)<\lambda_*$, and fix a
unit eigenvector $u$ for $\lambda$. Use $w=u_i^2$. For a lower bound
$y\le d$ put $\alpha=[1+f-\lambda_*/y]_+^2$ if $y>0$ and $\alpha=0$ otherwise,
where $[a]_+=\max(a,0)$. The dot product of $p'$, padded with zero at
$i$, with $u$ equals $(1+f-\lambda/d)u_i$. Projecting $u$ onto the
contrasts on $S$ and, separately, isolating the mode $u$ in the
spectral expansion of $U$ gives
\begin{equation}\label{eq:eigen}
 \alpha w\le (r-f)(1-(1+f)w),\qquad
 U\le h(r-f)-(h-\lambda_*)\alpha w .
\end{equation}
If $y>\lambda_*$ and $s>2\lambda_*$, average \eqref{eq:localdegree}
with weights $p_j$ and use $\sum_j p_j u_j=(1-\lambda/d)u_i$.
Jensen's inequality yields
\begin{equation}\label{eq:eigenv}
                    v\le D-\frac{(s-\lambda_*)^2}s(1-\lambda_*/y)^2 w .
\end{equation}

Take $\beta=0$ through order 33, $\beta=4$ at 34 and 35, and
$\beta=28/5$ at 36. With $x=H\lambda_*^2/(n+\beta)$ our scalar test is
\begin{equation}\label{eq:target}
               \mathcal B_i\le\Psi(x(1+\beta w))/H .
\end{equation}
Here $0<x(1+\beta)<1/2$. By \eqref{eq:mass} and monotonicity this
implies $\mu_i\ge x(1+\beta u_i^2)$. For every real $a$,
\[
 \sum_i(u_i-a)^2\ge1,\qquad
 \sum_i u_i^2(u_i-a)^2\ge\frac1n\left(\sum_i u_i(u_i-a)\right)^2
                 =\frac1n .
\]
Thus \eqref{eq:circuit} gives the contradiction
\[
     H\lambda^2/n\ge\Var_\mu(u)\ge x(1+\beta/n)=H\lambda_*^2/n .
\]
It is essential that the same eigenvector enters the scalar test
and the variance.

\subsection{Rational enclosures}\label{sec:boxes}

We describe the complete interval calculation in
\texttt{anc/intervals.py}. First test \eqref{eq:upper} at every order
and \eqref{eq:diam} through 11. For $n\ge12$ start with
$[f,1]\times[0,D]\times[0,1]$ for $(r,d,w)$. On a box
$[a,b]\times[y,d_+]\times[p,q]$ proceed as follows.

\begin{enumerate}
\item Reduce $d_+$ to at most $s/(1+a)$. When $\alpha>0$, reduce $q$
to at most $(b-f)/(\alpha+(1+f)(b-f))$ by \eqref{eq:eigen}. Discard
empty boxes. Try \eqref{eq:target} first using the upper bound
$d_+[1+(1-a)\phi(2D/d_+)]$ from \eqref{eq:mass}. Use $q$ on the
right of \eqref{eq:target} here and below, since $\Psi$ is decreasing.

\item Otherwise take
\[
 \widehat U=h(b-f)-(h-\lambda_*)\alpha p,\qquad
 \widehat V=\widehat U-y(a-f)^2,\qquad
 \widehat E=nd_+-\frac{d_+^2(1+a)^2}{d_+(b+2fb-f^2)+\widehat U}.
\]
Discard if $\widehat V<0$ before computing $\widehat E$, or if
$\widehat E<0$ afterwards. To justify $\widehat E$, in
\eqref{eq:Ebound} first increase $U$, use $a$ in the numerator
factor and $b$ in the denominator factor. The resulting bound is
nondecreasing in $d$, since $n(b+2fb-f^2)\ge(1+a)^2$.
Indeed $n(r+2fr-f^2)-(1+r)^2$ is concave and nonnegative at
$f,1$. For \eqref{eq:tri} take $\widehat E$ and $(t-2y)/2$ as
upper bounds for $E_0,m_0$. Use \eqref{eq:max} with the resulting
$\widehat F^2$ and $\widehat V$.

\item Bound $v$ by $\min(D,1-y/t+\sqrt{(b-f)t(D-1+d_+/t)})$
and also by \eqref{eq:eigenv} at $p$ when applicable. In
\eqref{eq:tri} bound $dr(1-2r)$ by $d_+b-2ya^2$, also taking
the minimum with $d_+b(1-2a)$ if $b<1/2$. Use the resulting upper
bound for $\mathcal G_i$ in \eqref{eq:tangent}, with $d_+,a$ for $d,r$ in
its first term. Use $z_0=6/5$ for $\beta=0$ and $29/25$ otherwise.

\item If \eqref{eq:target} is still undecided, bisect a coordinate
with largest weight among $2(b-a),(d_+-y)/15,q-p$, in that order
for ties, replacing the last weight by zero if $\beta=0$. Require
both closed halves to pass. An undecided box at depth 35 rejects.
\end{enumerate}

All operations use rational bounds. A square root of $x\ge0$ is
enclosed between $\lfloor\sqrt{\lfloor10^{20}x\rfloor}\rfloor/10^{10}$
and that value plus $10^{-10}$. For a logarithm with argument at
least one, divide by two until the argument is in $[1,2)$ and add
back the corresponding multiples of $\log2$. For each argument $y$
in $[1,2]$ use $z=(y-1)/(y+1)$ and
\[
 0\le\log y-2\sum_{j=0}^{15}\frac{z^{2j+1}}{2j+1}
       \le\frac{2\cdot3^{-33}}{33(1-1/9)}<10^{-16}.
\]
In particular an upper bound for $A_0$ uses the upper logarithm and
one for $B_0$ uses the lower logarithm. All bounds in the tests are
rounded outwards.

\paragraph{The next order.}
At $n=37$ the lower endpoint presents a difficulty. For instance,
take $h=1.7162$, $k=18.34$, $\beta=28/5$ and $z_0=29/25$.
The upper test \eqref{eq:upper} holds. Now consider the point
$(r,d,w)=(1/20,1.17,0)$ in the scalar test. It satisfies
$d(1+r)\le s$ and the constraint on $w$ in \eqref{eq:eigen}.
Taking both endpoints in each coordinate equal to its value gives
$\widehat V=.03756$, $\widehat F^2>1.46$ and $z=\widehat V$
in \eqref{eq:max}. The two upper bounds for $\mathcal B_i$ in
steps 1 and 3 exceed $1.90$ and $1.693$, respectively, while
$\Psi(x)/H<1.690$. Thus finer subdivision alone cannot certify
this choice of parameters. The point need not come from a network.

\clearpage
\section{The certificates and completion of the proof}\label{sec:replay}

\begin{lemma}\label{lem:cert}
At each order in Table~\ref{tab:intervals} the interval tests in
Section~\ref{sec:boxes} pass, and there are coefficients in
\eqref{eq:endpoints}--\eqref{eq:varadd} and a matrix $Z$ satisfying
both strict definiteness tests of Section~\ref{sec:finite}.
\end{lemma}

\begin{proof}[Proof by rational certificates]
The file \texttt{anc/certificates.jsonl} contains one JSON object per
line, in increasing order from 4 through 36. The fields
\texttt{n}, \texttt{h}, \texttt{k} give the order and exact interval
parameters. Divide all remaining coefficients by the positive integer
\texttt{den}. The rows of \texttt{Z} give $Z$ in rank coordinates,
rank 1 first on both axes.
The array \texttt{endpoint} lists the two coefficients in
\eqref{eq:endpoints} for each of $XX,YY,XY$ in that order.
The rows of \texttt{C} are $(c_{mm}',\ldots,c_{mn}')$ in increasing
order of $m=2,\ldots,n-1$. The nonnegative coefficient in
\eqref{eq:varadd} is \texttt{circuit}.

Here are the matrix calculations in \texttt{anc/replay.py}.
Use the contrasts $e_i-e_n$ for the test of $Z+Z\T$. For
\eqref{eq:form} order the pairs $i<j$ lexicographically. The edge
matrices $L^{ij}=(e_i-e_j)(e_i-e_j)\T$ form a basis of the centered
symmetric matrices, by their off-diagonal entries. Use this basis
for $Y$. For $X$ take differences of all but the last basis matrix
with the last, imposing trace zero since every trace is two.

The program forms the lower triangle of twice the matrix of
\eqref{eq:form}, with $X$ variables first. For edge vectors $p,q$
and any multiplier $B$ the elementary entry is
$\ip{qq\T}{Bpp\T}=(q\T Bp)(q\T p)$. For the terms involving
$K,N$, apply the defining vector formulas to $pp\T$ and pair with
$qq\T$. For instance, on the first $m$ coordinates, before subtracting
the mean, $f_m(pp\T)$ has entries
\[
 \left(a_m+\frac b{m-1}\right)p_i^2
        -\frac{2a_m}m p_i\sum_{j\le m}p_j ,
\]
up to a common constant. Within each diagonal block add the coefficient
array to its transpose. The mixed block enters once in the lower
triangle. All denominators are cleared by a common multiple with
exact divisibility required at each conversion.

For each matrix, round entries down to units of $2^{-55}$ and subtract
the dimension in units from every diagonal. The symmetric rounding
error has maximum absolute row sum at most the dimension in units.
Thus this gives a lower matrix in semidefinite order. At each positive
pivot form the Schur complement of the current matrix, again rounding
down and subtracting the new dimension on its diagonal. In integer
units the update for remaining indices is
\[
       a_{ij}\ \longleftarrow\ a_{ij}
       +\left\lfloor\frac{-a_{ik}a_{jk}}{a_{kk}}\right\rfloor
       -d'\one_{\{i=j\}},
\]
where $k$ is the pivot index and $d'$ the number of remaining indices.
If all pivots are positive, backward induction by the Schur complement
criterion proves strict positive definiteness of the original matrix.

Run \texttt{python3 -I anc/replay.py} with standard Python 3.10 or
later and assertions enabled. The interval and matrix
tests use the same $h,k$ in each record. The following are the minima
of the compensated pivots over the indicated orders, in lattice units.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Orders & Largest dimension & $Z+Z\T$ & Joint form\\
\midrule
$4$--$11$  & 109 & 15704120451124065 & 1615108228075373\\
$12$--$20$ & 379 & 10297357049839987 & 16355754193983\\
$21$--$33$ & 1055 & 6316986510418816 & 66213659175460\\
$34$ & 1121 & 6283771173006204 & 83269941432321\\
$35$ & 1189 & 5847056686874950 & 49449454808032\\
$36$ & 1259 & 5783350090245681 & 34816606374248\\
\bottomrule
\end{tabular}
\end{center}
All interval tests pass. The last three partitions visit respectively
$977$, $1225$ and $9067$ boxes, including internal nodes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:cert} completes the induction of
Section~\ref{sec:finite}. Together with Section~\ref{sec:descent}
and scaling this proves, throughout both ranges for $n\ge2$,
\[
                    (\tr L)\gamma(L)\ge(n-1)H_{n-1},
\]
with equality only for constant positive conductances on the complete
graph. By \eqref{eq:discrete}, equality for a stationary reversible
chain also requires zero holding mass. The resulting chain is simple
random walk on $K_n$, which attains the bound. The one-state claim
follows from the time-zero convention.
\end{proof}

\end{document}